\documentclass[11pt]{article}
\usepackage{libertine}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=0.9in]{geometry}
\usepackage{booktabs}
\usepackage{xurl}
\usepackage[colorlinks=false]{hyperref}
\usepackage{microtype}
\let\origunderscore\_
\renewcommand{\_}{\origunderscore\allowbreak}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{remark}

\DeclareMathOperator{\lcmop}{lcm}
\newcommand{\E}{\mathbb{E}}
\DeclareUnicodeCharacter{2115}{\ensuremath{\mathbb N}}
\DeclareUnicodeCharacter{2124}{\ensuremath{\mathbb Z}}
\DeclareUnicodeCharacter{2264}{\ensuremath{\le}}
\DeclareUnicodeCharacter{2200}{\ensuremath{\forall}}
\DeclareUnicodeCharacter{2192}{\ensuremath{\to}}
\DeclareUnicodeCharacter{00AC}{\ensuremath{\neg}}
\DeclareUnicodeCharacter{03C3}{\ensuremath{\sigma}}
\begin{document}
\title{No single vincular pattern of length at least four is homomesic under Lehmer code rotation}
\hypersetup{pdftitle={No single vincular pattern of length at least four is homomesic under Lehmer code rotation},pdfauthor={Responsible person: Yufeng Liu}}
\author{Responsible person: Yufeng Liu\\
Hokkaido University\\
ORCID 0009-0006-8032-7848\\
\small (Primarily AI-generated text; no human author claimed)}
\date{Version 4, 24 December 2026}
\maketitle
\begin{abstract}
Elder, Lafreni\`ere, McNicholas, Striker, and Welch (Math.\ Comp.\ 93 (2024), 921--976) asked in Problem~4.36 which permutation patterns are homomesic under Lehmer code rotation. The preceding note~\cite{prior} settled the single-pattern question in several cases and left two ranges open: $n>k\ge5$, and the length-4 vincular patterns that are neither classical nor consecutive for $n>4$. This note settles both ranges.

We prove that no single vincular pattern of length $k\ge4$ is homomesic, for any adjacency mask and any $n\ge k$. This includes all classical and all consecutive patterns.

Write $L_i$ for the Lehmer digits, with $0$-based positions. The sign $(-1)^{L_{n-2}+L_{n-4}}$ is constant on each orbit and sums to zero over $S_n$, so a homomesic statistic $f$ must satisfy $\sum_{\sigma\in S_n}f(\sigma)(-1)^{L_{n-2}+L_{n-4}}=0$. For a pattern count this is a polynomial equation of degree at most two in $m=n-k$. Homomesy also forces $k!$ to divide $\lcmop(1,\dots,n)$ times the number of placements of the pattern. For large $k$ the two conditions contradict each other, except for the mask $1\cdots101$, which needs the similar signs $(-1)^{L_{n-2}+L_{n-D}}$ for $D=6$ and $D=8$. For $5\le k\le19$ finitely many cases remain, and the signs with $D$ close to $n$ exclude all but eight patterns, for which two orbit sums are compared.

The theorem is formalized in Lean~4, including the finite computations, which are evaluated by the Lean kernel.
\end{abstract}

\section{Prior knowledge and what is proved here}\label{sec:prior}
Elder, Lafreni\`ere, McNicholas, Striker, and Welch~\cite{elder} introduced the Lehmer code rotation on $S_n$ (their Section~4; FindStat Map~149), proved that all of its orbits have size $\lcmop(1,\dots,n)$ (their Theorem~4.8), that each Lehmer digit and each adjacent digit pair is uniform over an orbit (Lemmas~4.9 and~4.10), and a parity invariant for digit pairs at distance two (Lemma~4.12). Problem~4.36 of~\cite{elder} asks: ``Characterize the permutation patterns that are homomesic for the Lehmer code rotation.''

The preceding note~\cite{prior} determined the homomesic linear combinations of length-3 classical, $a$-$bc$, and consecutive patterns, and proved that no single classical or consecutive pattern of length~4 is homomesic for any $n\ge4$, and that no single vincular pattern of length $k\ge4$ is homomesic at $n=k$. It stated explicitly that the case $n>k\ge5$ and the length-4 vincular patterns that are neither classical nor consecutive for $n>4$ remain open.

\begin{theorem}\label{thm:main}
Let $k\ge4$ and $n\ge k$. For every pattern ${\rm pat}\in S_k$ and every adjacency mask, the number of occurrences of the pattern is not homomesic under Lehmer code rotation on $S_n$.
\end{theorem}

The theorem is formalized in Lean (\texttt{vincular\_single\_not\_homomesic}). The proof has the following parts.

\begin{center}\small
\begin{tabular}{@{}lll@{}}
\toprule
range & where & Lean theorem\\
\midrule
$k=4$ & Theorem~\ref{thm:T1} & \texttt{vincular4\_single\_not\_homomesic}\\
last four letters adjacent & Theorem~\ref{thm:T2} & \texttt{endBlock4\_single\_not\_homomesic}\\
$k\ge20$, mask not $1\cdots101$ & Theorem~\ref{thm:T4} & \texttt{vincular\_single\_not\_homomesic\_of\_twenty\_le}\\
$k\ge20$, mask $1\cdots101$ & Theorem~\ref{thm:m101} & \texttt{vincular101\_not\_homomesic}\\
$5\le k\le19$ & Theorem~\ref{thm:mid} & \texttt{vincular\_single\_not\_homomesic\_mid}\\
\bottomrule
\end{tabular}
\end{center}

For every $k\ge4$ and every mask except $1\cdots101$, Theorem~\ref{thm:T3} gives a weaker statement whose proof needs no finite computation: the count is homomesic for at most two values of $n$. No other solution of Problem~4.36 was found in the literature; the companion paper~\cite{adams} addresses cyclic sieving for this map, not homomesic patterns. Theorem~\ref{thm:main} concerns single patterns. Linear combinations of patterns can be homomesic; see~\cite{prior,combos,lower}.

Section~\ref{sec:setup} fixes notation. Section~\ref{sec:char} introduces the character $\chi$ and the forced vanishing of $\sum_\sigma{\rm occ}(\sigma)\chi(\sigma)$. Section~\ref{sec:avg} reduces this sum to tail coefficients that depend only on which of the last four positions a placement uses. Section~\ref{sec:cancel} pairs the classes, Section~\ref{sec:size} compares them in absolute value, and Section~\ref{sec:count} counts the placements in each class. Sections~\ref{sec:T2} and~\ref{sec:T3} draw the first conclusions for general $k$. Section~\ref{sec:int} adds the divisibility condition and settles $k\ge20$ for all masks but one, Section~\ref{sec:mask101} treats the mask $1\cdots101$, Section~\ref{sec:T1} treats $k=4$, and Section~\ref{sec:small} treats $5\le k\le19$.

\section{Setup}\label{sec:setup}
Write a permutation $\sigma\in S_n$ in one-line notation $\sigma_0\dots\sigma_{n-1}$ with values in $\{0,\dots,n-1\}$; the Lean formalization uses $0$-based positions $0,\dots,n-1$ and values in $\mathrm{Fin}\,n$. The Lehmer code of $\sigma$ is $L(\sigma)=(L_0,\dots,L_{n-1})$ with
\[
 L_i = |\{j>i : \sigma_j<\sigma_i\}|, \qquad 0\le L_i\le n-1-i,
\]
(\cite[Definition~4.1]{elder}; \texttt{lehmerCodeOf}). Lehmer code rotation replaces each digit by $L_i+1\bmod (n-i)$ (1-based: $+1\bmod (n+1-i)$; \cite[Definition~4.4]{elder}; \texttt{lehmerRot}). Its order is $\mathrm{period}(n):=\lcmop(1,\dots,n)$, every orbit has exactly $\mathrm{period}(n)$ elements, and there are $n!/\mathrm{period}(n)$ orbits. A statistic $f\colon S_n\to\mathbb{Z}$ is homomesic if its average is the same on every orbit; since all orbits have the same size this is equivalent to the orbit sum $\sum_{x\in\mathcal{O}(\sigma)}f(x)$ being independent of $\sigma$ (\texttt{isHomomesicZ\_iff\_sum\_eq}).

Fix a pattern ${\rm pat}\in S_k$ and an adjacency mask ${\rm adj}\in\{0,1\}^{k-1}$, where ${\rm adj}_i=1$ requires the matched positions $i$ and $i+1$ to be consecutive. The count ${\rm occ}_{{\rm pat},{\rm adj}}(\sigma)$ (\texttt{occGen}) is the number of strictly increasing position tuples ${\rm idx}\colon\{0,\dots,k-1\}\to\{0,\dots,n-1\}$ that respect the mask and whose values $\sigma_{{\rm idx}\,0},\dots,\sigma_{{\rm idx}\,(k-1)}$ have relative order ${\rm pat}$. The mask $0\cdots0$ gives the classical count and the mask $1\cdots1$ gives the consecutive count. We write $m=n-k$ for the slack.

Throughout, $L_i$ uses $0$-based positions, so the last four positions are $n-4,n-3,n-2,n-1$ and their digits are $L_{n-4},L_{n-3},L_{n-2},L_{n-1}$ with moduli $4,3,2,1$; in particular $L_{n-1}=0$ always.

\section{An orbit character}\label{sec:char}
For $n\ge4$ define
\[
 \chi(\sigma)=(-1)^{L_{n-2}+L_{n-4}} \qquad(\texttt{chi}).
\]
Under one rotation step $L_{n-2}$ increases by $1\bmod 2$ and $L_{n-4}$ increases by $1\bmod 4$; the parity of their sum is unchanged, because $L_{n-4}+1$ has the same parity as $L_{n-4}$ plus $1$ mod~2 and the two increments cancel mod~2 (this is the distance-two parity invariant, Lemma~4.12 of~\cite{elder}, at $i=n-4$; \texttt{chi\_lehmerRot\_pow}). Hence $\chi$ is constant on every orbit. The zero code and the code with a single $1$ at position $n-2$ lie on orbits with $\chi=1$ and $\chi=-1$ respectively, and a direct count over $S_n$ gives $\sum_\sigma\chi(\sigma)=0$ (\texttt{sum\_chi\_eq\_zero}; indeed right multiplication by the transposition of the last two positions negates $\chi$, \texttt{chi\_mul\_swap\_last\_two}).

\begin{lemma}[\texttt{sum\_mul\_chi\_eq\_zero\_of\_homomesic}]
If $n\ge4$ and $f\colon S_n\to\mathbb{Z}$ is homomesic, then $\sum_\sigma f(\sigma)\chi(\sigma)=0$.
\end{lemma}
Indeed $\chi$ is constant on orbits, so the sum splits as a sum over orbits of $\chi(\mathcal{O})\sum_{x\in\mathcal{O}}f(x)$. Homomesy makes every orbit sum equal to a common value $S$, and all orbits have the same size, so $\sum_\sigma\chi(\sigma)=0$ gives $\sum_{\mathcal{O}}\chi(\mathcal{O})=0$. The whole sum is therefore $S\cdot0=0$. The condition is necessary, not sufficient; Section~\ref{sec:T1} shows that at fourteen points below it holds while homomesy still fails.

For $f={\rm occ}_{{\rm pat},{\rm adj}}$, expand the count as a sum over placements and interchange the sums:
\begin{equation}\label{eq:expand}
 \sum_\sigma{\rm occ}(\sigma)\chi(\sigma)=\sum_{J}{\sum_\sigma \mathbf{1}[\sigma|_J\sim{\rm pat}]\,\chi(\sigma)},
\end{equation}
where $J$ runs over the strictly increasing tuples respecting ${\rm adj}$ (\texttt{sum\_occGen\_mul\_chi}). Divide by $n!$ and name the summand.

\section{Tail coefficients and the averaging lemma}\label{sec:avg}
For a placement $J$ let
\[
 c(J)=\frac{1}{n!}\sum_\sigma \mathbf{1}[\sigma|_J\sim{\rm pat}]\,\chi(\sigma) \qquad(\texttt{tailCoeff}),
\]
the average of $\chi$ over the permutations matching ${\rm pat}$ at $J$. By~\eqref{eq:expand}, homomesy forces $\sum_J c(J)=0$, the sum over all placements respecting the mask.

Write the last four positions with offsets $t=0,1,2,3$ for $n-4,n-3,n-2,n-1$, and let $T(J)\subseteq\{0,1,2,3\}$ be the set of offsets that $J$ uses (\texttt{UsesTail}). The digit $L_{n-2}$ is the indicator $\mathbf{1}[\sigma_{n-1}<\sigma_{n-2}]$, and $L_{n-4}$ counts, among the last four values, those smaller than $\sigma_{n-4}$ (\texttt{chi\_eq\_lastFour}); so $\chi$ depends only on the relative order of the last four values.

\begin{lemma}[Averaging; \texttt{tailCoeff\_congr}]
$c(J)$ depends only on $T(J)$ (and on ${\rm pat}$), not on $n$ or on the remaining positions of $J$.
\end{lemma}
Let $R=J\cup\{n-4,n-3,n-2,n-1\}$ with $r=|R|$, and let $\iota$ be the increasing enumeration of $R$. For a function $F$ of $\sigma\circ\iota$ alone, averaging over the extensions $\tilde\pi$ of permutations $\pi\in S_r$ ($(\sigma\circ\tilde\pi)\circ\iota=(\sigma\circ\iota)\circ\pi$, \texttt{stdPerm\_mul\_viaEmbedding}) gives $\sum_{\sigma\in S_n}F(\sigma)=\frac{n!}{r!}\sum_{\rho\in S_r}F(\rho)$ (\texttt{sum\_perm\_eq\_mul\_sum\_perm}): the inner sum over $\pi$ is a full sum over $S_r$ and does not depend on $\sigma$. Both ingredients of $c(J)$, the matching condition on $J$ and $\chi$, are functions of $\sigma\circ\iota$, so $c(J)$ is an average over $S_r$. Two placements with the same $T$ give the same $r=k+4-|T|$, the same positions of $J$ inside $R$, and the same positions of the last four entries inside $R$; hence the same average. Write $c_S$ for the common value on the class $T=S$ (\texttt{patCoeff}, evaluated at the reference size $k+4$).

\section{Cancellation under swapping the last two positions}\label{sec:cancel}
Right multiplication by the transposition of positions $n-2$ and $n-1$ negates $\chi$ and fixes $L_{n-4}$. Pair each placement $J$ with the placement $J'$ obtained by exchanging the roles of $n-2$ and $n-1$.

If $J$ uses neither $n-2$ nor $n-1$, the matching condition is unchanged under the swap while $\chi$ changes sign, so $c(J)=0$ (\texttt{tailCoeff\_eq\_zero}).

If $J$ uses exactly one of them, the partner $J'$ uses the other one, and correspondingly $c(J')=-c(J)$ (\texttt{tailCoeff\_swap}): in the $S_r$ average the same swap negates $\chi$ and moves the matched position from one tail slot to the other.

The mask decides whether the pairing stays inside the placement set. Let $y={\rm adj}_{k-2}$ be the last mask bit, the one between pattern positions $k-2$ and $k-1$.

If $y=0$, the partner of a legal placement is legal, the two classes $T$ and $T\triangle\{2,3\}$ cancel, and only placements using both $n-2$ and $n-1$ survive. Call these the $M$ classes.

If $y=1$, a placement using $n-1$ must also use $n-2$ (the last two pattern positions are adjacent, and $n-1$ can only be the last of them), so the classes using $3$ but not $2$ are empty. The unpaired placements are those ending at $n-2$ but not $n-1$, and then $y=1$ forces the last two positions to be $(n-3,n-2)$. Call these the $U$ classes; their coefficients are $c_{\{0,1,2\}}$ and $c_{\{1,2\}}$.

Only six coefficients can therefore occur with $2\in T$. The $M$ coefficients are $c_{0123},c_{023},c_{123},c_{23}$, with the subscript listing all of $T$; write $c_{ab}$ for the one with $a=\mathbf{1}[0\in T]$ and $b=\mathbf{1}[1\in T]$ (so $c_{11}=c_{0123}$, $c_{10}=c_{023}$, $c_{01}=c_{123}$, $c_{00}=c_{23}$). The $U$ coefficients are named by class size: $u_3=c_{012}$ and $u_2=c_{12}$.

\section{Two size estimates}\label{sec:size}
\begin{lemma}[\texttt{abs\_tailCoeff\_full}]
If $J$ uses all four tail positions then $|c(J)|=1/k!$.
\end{lemma}
Then $\chi(\sigma)$ is determined by the relative order of the four tail values, which the matching condition fixes, so every matching $\sigma$ contributes the same sign; the matching permutations are exactly $n!/k!$ in number.

\begin{lemma}[\texttt{abs\_tailCoeff\_lt}]
If $k\ge4$ and $J$ uses $n-4,n-3,n-2$ but not $n-1$, or uses $n-4,n-2,n-1$ but not $n-3$, then $|c(J)|<1/k!$.
\end{lemma}
In the $S_r$ average on $R=J\cup\{\text{last four}\}$ with $r=k+1$, the missing tail position is a free slot: inserting its value at two different ranks among the matched values gives two matching permutations with opposite signs of $\chi$, so the signs are not constant on the matching set and the average is strictly smaller in absolute value than the full-class bound. The hypothesis $k\ge4$ is used to have at least four matched positions. In particular
\[
 |c_{0123}|=\frac1{k!},\qquad |c_{023}|<\frac1{k!},\qquad |u_3|<\frac1{k!}
\]
(\texttt{abs\_patCoeff\_full}, \texttt{abs\_patCoeff\_023\_lt}, \texttt{abs\_patCoeff\_012\_lt}).

\section{Counting placements by tail use}\label{sec:count}
Let $x={\rm adj}_{k-3}$ and $w={\rm adj}_{k-4}$ be the mask bits before $y$, and let $b$ be the number of blocks (maximal runs of consecutive pattern positions) among the first $k-2$ pattern positions; $b$ is one more than the number of zeros among the first $k-3$ mask bits. Write $A_j(p)$ for the number of mask-respecting placements of the first $j$ pattern positions inside $[0,p)$ and $E_j(p)$ for the number whose last position is exactly $p-1$. Splitting on whether the last position is used gives $A_j(p)=A_j(p-1)+E_j(p)$, and $E_j(p)$ equals $E_{j-1}(p-1)$ if the intervening mask bit is $1$ and $A_{j-1}(p-1)$ if it is $0$; induction gives
\[
 A_j(p)=\tbinom{p-j+b_j}{b_j},\qquad E_j(p)=\tbinom{p-j+b_j-1}{b_j-1}\qquad(p\ge j),
\]
where $b_j$ is the block count of the first $j$ positions (\texttt{A\_eq\_choose}, \texttt{E\_eq\_choose} in \texttt{LehmerChar\_Count}). A class count is an $A$ or an $E$ for the head of the pattern, with the tail positions pinned; the six surviving class cardinalities are (\texttt{card1111\_binom} and its analogues in \texttt{LehmerChar\_General}):

\begin{center}\small
\begin{tabular}{@{}lll@{}}
\toprule
class & coefficient & cardinality, by case on $(x,w)$\\
\midrule
$\{0,1,2,3\}$ & $c_{11}$ & $w=1$: $\binom{m+b-1}{b-1}$;\enspace $(x,w)=(1,0)$: $\binom{m+b'-1}{b'-1}$;\enspace $x=w=0$: $\binom{m+b-2}{b-2}$\\
$\{0,2,3\}$ & $c_{10}$ & $0$ if $x=1$;\enspace $x=0$: $\binom{m+b-2}{b-1}$\\
$\{1,2,3\}$ & $c_{01}$ & $(x,w)=(1,0)$: $\binom{m+b'-1}{b'}$;\enspace $(0,0)$: $\binom{m+b-2}{b-1}$;\enspace $0$ if $w=1$\\
$\{2,3\}$ & $c_{00}$ & $0$ if $x=1$;\enspace $x=0$: $\binom{m+b-2}{b}$\\
$\{0,1,2\}$ & $u_3$ & $(1,1)$: $[m\ge1]\binom{m+b-2}{b-1}$;\enspace $(1,0)$: $\binom{m+b'-1}{b'}$;\enspace $x=0$: $\binom{m+b-2}{b-1}$\\
$\{1,2\}$ & $u_2$ & $0$ if $x=1$;\enspace $x=0$: $\binom{m+b-2}{b}$\\
\bottomrule
\end{tabular}
\end{center}

Here $b'$ is the block count of the first $k-3$ pattern positions; it is used only when $(x,w)=(1,0)$, where $b'=b-1$. (If $w=1$, the positions $k-4$ and $k-3$ are in the same block and the two counts agree.) At $m=0$ the only placement uses all four tail positions, so every class except $\{0,1,2,3\}$ is empty, and a binomial coefficient with a negative upper argument (which occurs only for $m=0$, $b=1$) is read as $0$. The rows for $\{0,1,2\}$ and $\{1,2\}$ are needed only when $y=1$, when their partner classes $\{0,1,3\}$ and $\{1,3\}$ are empty; when $y=0$ each of them cancels against its partner (Section~\ref{sec:cancel}). The table is the content of \texttt{tail\_sum\_formula} and the four lemmas \texttt{sum\_eq\_xw\_true}, \texttt{sum\_eq\_x\_true\_w\_false}, \texttt{sum\_eq\_x\_false\_w\_true}, \texttt{sum\_eq\_x\_false\_w\_false}. The case $x=0$, $w=1$, $b=1$ is separate (\texttt{sum\_eq\_x\_false\_w\_true\_b1}): the tail sum is $c_{11}+[m\ge1]\bigl(c_{10}+y\,u_3+(m-1)(c_{00}+y\,u_2)\bigr)$.

\section{Patterns ending in an adjacent block of four}\label{sec:T2}
\begin{theorem}[\texttt{endBlock4\_single\_not\_homomesic}]\label{thm:T2}
Let $k\ge4$, $n\ge k$, and suppose the mask requires the last four pattern positions to be pairwise consecutive ($x=w=y=1$). Then ${\rm occ}_{{\rm pat},{\rm adj}}$ is not homomesic in $S_n$, for any pattern ${\rm pat}$.
\end{theorem}
This is the case $(x,w)=(1,1)$ of the table: the tail sum is $c_{11}\binom{m+b-1}{b-1}+y\,u_3[m\ge1]\binom{m+b-2}{b-1}$ with $y=1$. At $m=0$ only the first term is present, and it is nonzero. For $m\ge1$, $\binom{m+b-2}{b-1}\le\binom{m+b-1}{b-1}$ and $|u_3|<|c_{11}|=1/k!$, so the second term is strictly smaller in absolute value than the first and the sum cannot vanish. The same argument with $y=0$ shows that $S(m)\ne0$ as soon as $x=w=1$.

\begin{theorem}[\texttt{consecutive\_single\_not\_homomesic}]\label{thm:T2p}
No single consecutive pattern of length $k\ge4$ is homomesic in any $S_n$ with $n\ge k$.
\end{theorem}
This is Theorem~\ref{thm:T2} with the all-ones mask. It extends the consecutive length-4 result of~\cite{prior} to every $k\ge4$.

\section{At most two values of \texorpdfstring{$n$}{n}}\label{sec:T3}
\begin{theorem}[\texttt{vincular\_single\_homomesic\_at\_most\_two}]\label{thm:T3}
Let $k\ge4$ and let the mask differ from $1\cdots101$. For every pattern ${\rm pat}\in S_k$ there is a set $E$ of integers with $|E|\le2$ such that ${\rm occ}_{{\rm pat},{\rm adj}}$ is not homomesic in $S_n$ for every $n\ge k$ with $n\notin E$.
\end{theorem}
\begin{theorem}[\texttt{classical\_single\_homomesic\_at\_most\_two}]
The same conclusion holds for every classical pattern of length $k\ge4$.
\end{theorem}
Only the vincular statement needs proof; the classical mask $0\cdots0$ differs from $1\cdots101$ since $k\ge4$. Homomesy forces the tail sum $S(m)=\sum_Jc(J)$ to vanish. In each case below $S(m)$ is a positive number times a polynomial in $m$ of degree at most two that is not identically zero, so it has at most two zeros.

Case $(x,w)=(1,1)$: $S(m)\ne0$ for every $m\ge0$, by the proof of Theorem~\ref{thm:T2}.

Case $(x,w)=(1,0)$: with $b'$ the block count of the first $k-3$ positions,
\[
 S(m)=\tbinom{m+b'-1}{b'-1}c_{11}+\tbinom{m+b'-1}{b'}(c_{01}+y\,u_3).
\]
Since $b'\binom{m+b'-1}{b'}=m\binom{m+b'-1}{b'-1}$, the sum is $\binom{m+b'-1}{b'-1}\bigl(b'c_{11}+m(c_{01}+yu_3)\bigr)/b'$, an affine function of $m$ with nonzero constant term $c_{11}$; at most one root.

Cases $x=0$, $w=1$, $b\ge2$ and $x=w=0$: every term is a binomial coefficient $\binom{m+b-2}{b-2}$, $\binom{m+b-2}{b-1}$, $\binom{m+b-2}{b}$, or, for $w=1$, $\binom{m+b-1}{b-1}$. Dividing by $\binom{m+b-2}{b-2}>0$ leaves a polynomial in $m$ of degree at most two whose value at $m=0$ is $c_{11}\ne0$; at most two roots.

Case $x=0$, $w=1$, $b=1$: the mask is $1\cdots100$ or $1\cdots101$. For $m\ge1$ the tail sum is affine in $m$: $c_{11}+c_{10}+yu_3+(m-1)(c_{00}+yu_2)$. If $y=0$ (mask $1\cdots100$), the value at $m=1$ is $c_{11}+c_{10}$ with $|c_{10}|<|c_{11}|$ (Section~\ref{sec:size}), hence nonzero; at most one root $m\ge1$, and $S(0)=c_{11}\ne0$. If $y=1$ the mask is the excluded $1\cdots101$, treated in Section~\ref{sec:mask101}.

In all cases $S(m)\ne0$ outside an explicit set of at most two values of $m$, hence of $n=k+m$; the finite set $E$ of the theorem is that set.

\section{A divisibility condition and lengths \texorpdfstring{$k\ge20$}{k at least 20}}\label{sec:int}
Let $B$ be the number of blocks of the whole pattern, that is, one more than the number of zeros of the mask. The number of placements in $S_n$ is $\binom{m+B}{B}$, and each is matched by $n!/k!$ permutations.

\begin{lemma}[\texttt{factorial\_dvd\_of\_homomesic}]\label{lem:int}
If ${\rm occ}_{{\rm pat},{\rm adj}}$ is homomesic in $S_n$, then $k!$ divides $\lcmop(1,\dots,n)\binom{m+B}{B}$.
\end{lemma}
\begin{proof}
The average of the count over $S_n$ is $\binom{m+B}{B}/k!$. Homomesy makes every orbit sum equal to $\lcmop(1,\dots,n)$ times this average, and an orbit sum is an integer.
\end{proof}

Let $p$ be a prime, let $p^e\le n<p^{e+1}$, and let $a=v_p(k!)-e$. The lemma gives $p^a\mid\binom{m+B}{B}$ if $a\ge0$. By Kummer's theorem, $v_p\binom{m+B}{B}$ is the number of carries when $m$ and $B$ are added in base $p$. If $a\ge1$, there is a carry out of some digit position $i-1$ with $i\ge a$, so $(m+B)\bmod p^i<B\bmod p^i\le B$. Since $p^a$ divides $p^i$, we have $(m+B)\bmod p^a\le(m+B)\bmod p^i$, and therefore
\begin{equation}\label{eq:residue}
 (m+B)\bmod p^a<B\le k
\end{equation}
(\texttt{mod\_lt\_of\_homomesic}). Since also $v_p\binom{m+B}{B}\le\log_p(m+B)$, the case $p=2$ gives
\begin{equation}\label{eq:two}
 2^{v_2(k!)}\le n\,(m+B)\le n^2 .
\end{equation}

Next we make the equation $S(m)=0$ integral. Put $K=k+1$ and $a_T=k!\,K(K+1)\,c_T$ for the six classes of Section~\ref{sec:cancel}.

\begin{lemma}\label{lem:aT}
Each $a_T$ is an integer with $|a_T|\le K(K+1)$. Moreover $a_{0123}=\pm K(K+1)$, and $a_{023}$, $a_{123}$, $a_{012}$ are multiples of $K+1$.
\end{lemma}
\begin{proof}
By Section~\ref{sec:avg}, $c_T$ is a sum of signs over the matching elements of $S_r$, divided by $r!$, where $r=k+4-|T|\le k+2$. There are $r!/k!$ matching elements, which gives the bound. The integer $r!$ divides $k!\,K(K+1)$, and it divides $k!\,K$ if $|T|=3$. The full class has $|c_{0123}|=1/k!$.
\end{proof}

\begin{proposition}[\texttt{root\_equation}]\label{prop:eq}
Suppose the count is homomesic in $S_n$, $m=n-k\ge1$, and the mask is not $1\cdots101$. Then one of the following holds, with $y$, $b$, $b'$ as in Section~\ref{sec:count}.
\begin{enumerate}
\item $x=0$, $b\ge2$, $B=b+2-y$, and there are a sign $s=\pm1$ and integers $t,q$ with $|t|\le(2+y)K$ and
\begin{equation}\label{eq:quad}
 b(b-1)K(K+1)\,s+b(K+1)\,t\,m+q\,m(m-1)=0 .
\end{equation}
\item $x=1$, $w=0$, $B=b'+2-y$, and $m$ divides $b'K$.
\item The mask is $1\cdots100$, $B=3$, and $m\le2K(K+1)+1$.
\end{enumerate}
\end{proposition}
\begin{proof}
The case $x=w=1$ is excluded by Section~\ref{sec:T2}. For $x=0$ and $b\ge2$, multiply $S(m)=0$ by $k!\,K(K+1)\,b(b-1)$ and divide by $\binom{m+b-2}{b-2}$, using $(b-1)\binom{m+b-2}{b-1}=m\binom{m+b-2}{b-2}$, $b(b-1)\binom{m+b-2}{b}=m(m-1)\binom{m+b-2}{b-2}$, and, if $w=1$, $\binom{m+b-1}{b-1}=\binom{m+b-2}{b-2}+\binom{m+b-2}{b-1}$. The result is~\eqref{eq:quad} with $(K+1)t=a_{023}+y\,a_{012}+a_{123}$ if $w=0$, the last term replaced by $a_{0123}$ if $w=1$, and $q=a_{23}+y\,a_{12}$; Lemma~\ref{lem:aT} gives the form of the first two coefficients and the bound on $t$. For $(x,w)=(1,0)$ the formula of Section~\ref{sec:T3} gives $b'K(K+1)s+(a_{123}+y\,a_{012})m=0$, and dividing by $K+1$ shows $m\mid b'K$. In the last case $a_{0123}+a_{023}+(m-1)a_{23}=0$ with a nonzero first part of absolute value at most $2K(K+1)$; so $a_{23}\ne0$ and $m-1\le2K(K+1)$.
\end{proof}

\begin{theorem}[\texttt{vincular\_single\_not\_homomesic\_of\_twenty\_le}]\label{thm:T4}
Let $k\ge20$ and $n\ge k$, and let the mask differ from $1\cdots101$. Then ${\rm occ}_{{\rm pat},{\rm adj}}$ is not homomesic in $S_n$ for any pattern ${\rm pat}$. In particular no classical pattern of length $k\ge20$ is homomesic.
\end{theorem}
\begin{proof}
For $m=0$ we have $S(0)=c_{0123}\ne0$, so let $m\ge1$.

\emph{A bound for $m$.} In every case of Proposition~\ref{prop:eq},
\begin{equation}\label{eq:root}
 m\le4(k-2)K(K+1)+k-2\le4(k+2)^3
\end{equation}
(\texttt{root\_bound\_sharp}, \texttt{root\_bound\_of\_homomesic}). This is clear in the last two cases, and for~\eqref{eq:quad} with $q=0$, where $m$ divides $(b-1)K(K+1)$. If $q\ne0$ and $m>4bK(K+1)+b$, then $m-1\ge3bK(K+1)+bK(K+1)$ and $m>b-1$, so $m(m-1)>3bK(K+1)\,m+b(b-1)K(K+1)$. The right-hand side is at least the sum of the absolute values of the other two terms, because $|(K+1)t|\le3K(K+1)$; so~\eqref{eq:quad} fails.

\emph{Lengths $k\ge40$.} Legendre's formula gives $v_2(k!)\ge k-\log_2k-1$. By~\eqref{eq:two} and~\eqref{eq:root}, $2^{v_2(k!)}\le(k+4(k+2)^3)^2$, which is false for every $k\ge40$.

\emph{Lengths $33\le k\le39$.} Let $N=m+B$, and let $a$ and $b$ be the exponents belonging to $p=2$ and $p=3$ for the largest $n$ allowed by~\eqref{eq:root}. By~\eqref{eq:residue}, $N=2^aj+r$ with $0\le r<B$, where $j\ge1$ because $N\ge B$, and $N\bmod3^b<k$. The bound~\eqref{eq:root} leaves $j\le J$ with the following values.
\begin{center}\small
\begin{tabular}{@{}lccccccc@{}}
\toprule
$k$ & 33 & 34 & 35 & 36 & 37 & 38 & 39\\
\midrule
$(a,b)$ & $(15,5)$ & $(15,5)$ & $(15,5)$ & $(17,6)$ & $(17,6)$ & $(18,6)$ & $(18,7)$\\
$J$ & 3 & 4 & 5 & 1 & 1 & 0 & 0\\
\bottomrule
\end{tabular}
\end{center}
For $k=33$ the entry is for $n<2^{17}$; for $n\ge2^{17}$ one has $(a,b)=(14,5)$ and $j\in\{7,8,9\}$. In all cases $(2^aj+r)\bmod3^b\ge k$ for $0\le r<k$ (with $2^{14}j+r\ge2^{17}-k$ in the exceptional case), a contradiction.

\emph{Lengths $20\le k\le32$.} In~\eqref{eq:quad} the integer $m$ divides $b(b-1)K(K+1)$. For every $b\le k-2$, $y\in\{0,1\}$, and every such divisor $m$, either $p^a\nmid\binom{m+B}{B}$ for one of the primes $p\in\{2,3,5,7\}$, or no integer $t$ with $|t|\le(2+y)K$ makes $b(b-1)K(K+1)/m+b(K+1)t$ divisible by $m-1$ (the sign $s$ is absorbed into $t$ and $q$). In the other two cases of Proposition~\ref{prop:eq} every $m$ is excluded by one of the four primes. This is a finite check that does not involve the pattern; Lean's kernel evaluates it (\texttt{lengthOK\_20}--\texttt{lengthOK\_32}).
\end{proof}

\section{The excluded mask}\label{sec:mask101}
The mask $1\cdots101$ ($x=0$, $w=1$, $b=1$, $y=1$) is excluded in Theorem~\ref{thm:T3} because $c_{10}+u_3$ can cancel $c_{11}$ exactly. For $m\ge1$ the tail sum is
\[
 S(m)=P+(m-1)R,\qquad P=c_{11}+c_{10}+u_3,\quad R=c_{00}+u_2 ,
\]
and both numbers have closed forms. Lemma~\ref{lem:closed} and Proposition~\ref{prop:mask101} show why the sign $\chi$ alone does not suffice for this mask. They are not used in the proof of Theorem~\ref{thm:main} and are not part of the formalization.

\begin{lemma}\label{lem:closed}
Let $k\ge4$ and $K=k+1$, and let $v_1,v_2,v_3,v_4\in\{1,\dots,k\}$ be the last four values of the pattern; they are distinct. Put $\varepsilon=(-1)^{[v_3<v_2]+[v_4<v_2]}$ and $\delta=(-1)^{[v_4<v_3]+[v_2<v_1]+[v_3<v_1]+[v_4<v_1]}$. Then
\begin{align*}
 k!\,K\,P&=\delta K+\begin{cases}2\varepsilon\,(K-v_2-|v_2-v_4|)&\text{if }v_3<v_4,\\ 2\varepsilon\,(v_2-|v_2-v_4|)&\text{if }v_3>v_4,\end{cases}\\
 k!\,K(K+1)\,R&=\begin{cases}2(K-v_4)(2v_3-v_4)&\text{if }v_3<v_4,\\ 2v_4(K+v_4-2v_3)&\text{if }v_3>v_4.\end{cases}
\end{align*}
\end{lemma}
\begin{proof}
In the full class every matching permutation has $\chi=\delta$, so $c_{11}=\delta/k!$. In the classes $\{0,2,3\}$ and $\{0,1,2\}$ the matched tail values are $v_2,v_3,v_4$, in this order, and one value is free; it lies in one of the $K$ gaps of the $k$ matched values, all equally likely. If $g$ is the number of matched values below the gap, then in the class $\{0,2,3\}$ the sign is $\varepsilon(-1)^{[v_4<v_3]}(-1)^{[g<v_2]}$, whose sum over $g=0,\dots,k$ is $\varepsilon(-1)^{[v_4<v_3]}(K-2v_2)$. In the class $\{0,1,2\}$ the sign is $\varepsilon(-1)^{[g<v_2]+[g<v_4]}$, whose sum is $\varepsilon(K-2|v_2-v_4|)$. Adding the two sums gives the first formula.

In the classes $\{2,3\}$ and $\{1,2\}$ the matched tail values are $v_3,v_4$, and two values are free. Insert the value at $n-4$ first, in the gap above $g$ matched values, and then the other one, in one of the $K+1$ gaps that result. Put $\eta(g)=(-1)^{[v_3\le g]+[v_4\le g]}$, which is $-1$ exactly when $\min(v_3,v_4)\le g<\max(v_3,v_4)$. In the class $\{2,3\}$ the inner sum is $(-1)^{[v_4<v_3]}\eta(g)(k-2g)$, and since $\sum_{g=0}^{k}(k-2g)=0$ the total is $-2(-1)^{[v_4<v_3]}\,|v_3-v_4|\,(K-v_3-v_4)$. In the class $\{1,2\}$ the second free value sits at $n-1$. As it increases, the sign changes when it passes $v_4$ and when it passes the value at $n-4$, and the order of these two values depends on whether $g\ge v_4$. The inner sum is $\eta(g)$ times $k-2(g-v_4)$ if $g\ge v_4$ and $k+2-2(v_4-g)$ if $g<v_4$, and the total is $2v_4(K-v_4)-2|v_3-v_4|(K-|v_3-v_4|)$. Adding the two totals and factoring gives the second formula.
\end{proof}

\begin{proposition}\label{prop:mask101}
Let $k\ge4$ and let the mask be $1\cdots101$. If $k\not\equiv3\pmod4$, then every pattern of length $k$ is homomesic for at most one value of $n\ge k$. If $k\equiv3\pmod4$, then there is a pattern of length $k$ with $\sum_\sigma{\rm occ}(\sigma)\chi(\sigma)=0$ for every $n\ge k+1$.
\end{proposition}
\begin{proof}
At $m=0$ we have $S(0)=c_{11}\ne0$. For $m\ge1$ the function $S$ is affine, so it has at most one zero unless $P=R=0$. Assume $P=R=0$; we show that $4\mid K$.

Note that $0<v_4<K$. Suppose $v_3<v_4$. Then $R=0$ gives $v_4=2v_3$, and $P=0$ gives $2(K-v_2-|v_2-v_4|)=\pm K$, so $K$ is even. If $v_2<v_4$, this reads $K-v_4=\pm K/2$; as $v_4<K$, we get $v_4=K/2$ and $v_3=K/4$. If $v_2>v_4$, it reads $K-2v_2+v_4=\pm K/2$, and $K/2$ is even because $K$ and $v_4=2v_3$ are. Suppose $v_3>v_4$. Then $2v_3=K+v_4$ and $2(v_2-|v_2-v_4|)=\pm K$, so $K$ and $v_4$ are even. If $v_2<v_4$, then $2v_2-v_4=\pm K/2$ and $K/2$ is even. If $v_2>v_4$, then $v_4=K/2$ and $2v_3=3K/2$, so $4\mid K$ again.

Conversely let $K=4c$ with $c\ge2$, that is, $k=4c-1$, and take a pattern whose last four values are $c-1,\,c+1,\,c,\,2c$; these are distinct and lie in $\{1,\dots,k\}$. Then $v_4=2v_3$, so $R=0$; and $\varepsilon=-1$, $\delta=1$, $K-v_2-|v_2-v_4|=2c$, so $k!\,K\,P=4c-4c=0$.
\end{proof}
The smallest case is $k=7$, where $144$ of the $5040$ patterns have $P=R=0$. Direct evaluation of $\sum_J c(J)$ at $n=8,9,10$ confirms this count, and the closed forms of Lemma~\ref{lem:closed} agree with direct summation for all $4\le k\le12$.

For the patterns with $P=R=0$ other characters are needed. For even $D$ with $4\le D\le n$ put
\[
 \varphi_D(\sigma)=(-1)^{L_{n-2}+L_{n-D}},
\]
so that $\varphi_4=\chi$. Under a rotation step both digits change parity, because their moduli $2$ and $D$ are even; so $\varphi_D$ is constant on orbits. The transposition of the last two positions negates $\varphi_D$. Hence $\sum_\sigma f(\sigma)\varphi_D(\sigma)=0$ for every homomesic $f$. The averaging lemma holds for $\varphi_D$ with the last $D$ positions in place of the last four.

For the mask $1\cdots101$ a placement is given by the last position $e$ of the block of length $k-2$ and the first position $f>e$ of the block of length two. If $f+1\le n-3$, the placement uses neither $n-2$ nor $n-1$ and contributes $0$. So $f=n-2$ with $k-3\le e\le n-3$, or $f=n-3$ with $k-3\le e\le n-4$. Let $S_D(m)$ be $k!$ times the sum of the averages of $\varphi_D$ over these $2m+1$ placements. If $e<n-D$, the only letters in the last $D$ positions are those of the last block, so the contribution does not depend on $e$; let $\rho_D$ be the sum of the two contributions for $f=n-2$ and $f=n-3$, times $k!$. There are $m-D+3$ such $e$ when $m\ge D-3$, and the remaining $2D-5$ placements contribute the same for all such $m$. Therefore
\begin{equation}\label{eq:slope}
 S_D(m)=S_D(D-3)+(m-D+3)\,\rho_D\quad(m\ge D-3),\qquad |S_D(D-3)|\le2D-5 .
\end{equation}
Hence a homomesic count satisfies
\begin{equation}\label{eq:slopebound}
 (m-D+3)\,|\rho_D|\le2D-5\qquad(m\ge D-3)
\end{equation}
(\texttt{slope\_bound}).

\begin{lemma}\label{lem:rho}
Let $v_3<v_4$, let $Y_1<\dots<Y_k$ be the order statistics of $k$ independent uniform variables on $[0,1]$, and put $s=1-2Y_{v_3}$, $t=1-2Y_{v_4}$, $j=D-4$. Then
\[
 \rho_D=\E\Bigl[\frac{1+t^{\,j+1}-(1+t)\,s^{\,j+1}}{j+1}+\frac{t^{\,j+2}-1}{j+2}\Bigr].
\]
If $v_4=2v_3=2c$, then
\[
 \rho_6=-\frac{8\,c\,(K-2c)(K-2c+1)(K-5c+2)}{3\,K(K+1)(K+2)(K+3)},
\]
and if in addition $K=5c-2$, then
\[
 \rho_8=\frac{64\,c\,(c-1)(2c-1)(3c-2)(3c-1)}{25\,(5c-2)(5c-1)(5c+1)(5c+2)(5c+3)} .
\]
\end{lemma}
\begin{proof}
Generate $\sigma$ from independent uniform variables, one for each position. Given that the placement matches, the matched values are $Y_1,\dots,Y_k$, and the other variables are still independent and uniform. Let $z$ be the variable at position $n-D$, and write $\mathrm{sg}(u)$ for the sign of $u$. A free later position contributes the factor $\mathrm{sg}(u-z)$ to $(-1)^{L_{n-D}}$, with mean $1-2z$, and the two matched letters contribute $h(z)=\mathrm{sg}(Y_{v_3}-z)\,\mathrm{sg}(Y_{v_4}-z)$.

For $f=n-2$ the digit $L_{n-2}$ is $0$ and there are $D-3$ free positions after $n-D$, so the conditional mean given $z$ and the matched values is $h(z)(1-2z)^{D-3}$. For $f=n-3$ there are $D-4$ free positions between $n-D$ and $n-3$, and the value $u$ at $n-1$ enters both digits; it contributes $\mathrm{sg}(u-Y_{v_4})\,\mathrm{sg}(u-z)$, with mean $1-2|Y_{v_4}-z|$. Adding the two cases gives $2h(z)(1-2z)^{j}w(z)$, where $w(z)=1-Y_{v_4}$ for $z<Y_{v_4}$ and $w(z)=1+Y_{v_4}-2z$ for $z>Y_{v_4}$. The function $h$ is $1$ for $z<Y_{v_3}$ and $z>Y_{v_4}$, and $-1$ in between. Integrating over $z$, with the substitution $u=1-2z$ and $1-Y_{v_4}=(1+t)/2$, gives the first formula.

The other two follow by expanding in powers of $Y_{v_3},Y_{v_4}$ and inserting
\[
 \E\bigl[Y_{v_3}^{\,\alpha}\,Y_{v_4}^{\,\beta}\bigr]=\frac{v_3(v_3+1)\cdots(v_3+\alpha-1)\;(v_4+\alpha)(v_4+\alpha+1)\cdots(v_4+\alpha+\beta-1)}{K(K+1)\cdots(K+\alpha+\beta-1)} .\qedhere
\]
\end{proof}
For $D=4$ the lemma gives $\rho_4=2(K-v_4)(2v_3-v_4)/(K(K+1))$, which is $k!\,R$ in Lemma~\ref{lem:closed}. The complement $\sigma_i\mapsto n-1-\sigma_i$ replaces $L_i$ by $n-1-i-L_i$. It changes $L_{n-2}$ and $L_{n-D}$ into $1-L_{n-2}$ and $D-1-L_{n-D}$, so it preserves $\varphi_D$, and it replaces each pattern value $v$ by $K-v$. This gives $\rho_D$ for $v_3>v_4$. In particular $\rho_4=0$ exactly if $v_4=2v_3$, or $v_3>v_4$ and $K-v_4=2(K-v_3)$, and then the last two formulas of Lemma~\ref{lem:rho} hold with $c=v_3$ and $c=K-v_3$, respectively.

The formalization avoids the expectation. It defines $K(K+1)\cdots(K+D-3)\,\rho_D$ as an integer sum of signs over the insertions of the free values (\texttt{tot}) and proves the closed forms for $D=4$, $6$, $8$ by polynomial summation (\texttt{tot4\_less}, \texttt{tot4\_greater}, \texttt{tot6\_less}, \texttt{tot6\_greater}, \texttt{tot8\_less}, \texttt{tot8\_greater}).

\begin{theorem}[\texttt{vincular101\_not\_homomesic}]\label{thm:m101}
Let $k\ge20$, $n\ge k$, and let the mask be $1\cdots101$. Then ${\rm occ}_{{\rm pat},{\rm adj}}$ is not homomesic in $S_n$ for any pattern ${\rm pat}$.
\end{theorem}
\begin{proof}
Here $B=2$. Assume the count is homomesic. First we show
\begin{equation}\label{eq:cap}
 m\le3(k+2)^2+1\ \text{ if }k\le39,\qquad m\le4(k+2)^3\ \text{ if }k\ge40 .
\end{equation}

If $\rho_4\ne0$, then $|\rho_4|\ge2/(K(K+1))$, and~\eqref{eq:slopebound} with $D=4$ gives $m\le1+\frac32K(K+1)$.

Let $\rho_4=0$, and let $c$ be as above, so that $1\le c$ and $2c\le k$. Suppose $K\ne5c-2$. Then $\rho_6\ne0$ and $m\le3+7/|\rho_6|$ by~\eqref{eq:slopebound} with $D=6$. For $20\le k\le39$ the bound~\eqref{eq:cap} is checked for every $c$ (\texttt{finite6}). For $k\ge40$ put $d=K-2c\ge1$. Then $c\,d(d+1)\ge d(K-d)\ge K-1=k$, because $c=(K-d)/2$ and $d+1\ge2$. So $|\rho_6|\ge8k/(3K(K+1)(K+2)(K+3))$, and $7/|\rho_6|\le\frac{21}{8k}(k+1)(k+2)(k+3)(k+4)<3(k+2)^3$.

Suppose $K=5c-2$. Then $c\ge5$, since $k\ge20$. Write
\[
 \rho_8=\frac{64}{25}\cdot\frac{c}{5c+3}\cdot\frac{c-1}{5c-2}\cdot\frac{2c-1}{5c-1}\cdot\frac{3c-2}{5c+1}\cdot\frac{3c-1}{5c+2}.
\]
All five fractions increase with $c$, and $1/\rho_8<130$ at $c=5$. By~\eqref{eq:slopebound} with $D=8$, $m\le5+11\cdot130=1435$, which is less than $3\cdot24^2+1$, and $k\ge22$. This proves~\eqref{eq:cap}.

For $k\ge40$, \eqref{eq:cap} contradicts~\eqref{eq:two} as in the proof of Theorem~\ref{thm:T4}. For $20\le k\le39$, every $m$ with $0\le m\le3(k+2)^2+1$ violates Lemma~\ref{lem:int} with $B=2$ at one of the primes $2,3,5,7$. This is a finite check that does not involve the pattern (\texttt{ok101\_20}--\texttt{ok101\_39}).
\end{proof}

\section{Length four}\label{sec:T1}
For $k=4$ the six coefficients can be tabulated for all $24$ patterns. The formalization decomposes the tail sum over all sixteen classes $T\subseteq\{0,1,2,3\}$ (\texttt{tailSum4\_eq\_classSum16}, \texttt{tailSum4\_formula} in \texttt{LehmerChar\_Table4}): the classes with $2,3\notin T$ contribute $0$, the paired classes cancel as in Section~\ref{sec:cancel}, and the survivors are the six classes $0123$, $023$, $123$, $23$, and, when $y=1$, $012$ and $12$, with the coefficient values of Table~\ref{tab:coef} (\texttt{coef0123}--\texttt{coef12} in \texttt{LehmerChar\_Coef4}, computed by kernel evaluation at minimal representatives and transported by the averaging lemma).

\begin{table}[ht]
\centering\footnotesize
\begin{tabular}{@{}lcccccc@{}}
\toprule
pattern & $0123$ & $023$ & $123$ & $23$ & $012$ & $12$\\
\midrule
1234 & 30 & 6 & 6 & 4 & 6 & 0\\
1243 & -30 & -6 & -6 & -4 & 18 & 4\\
1324 & 30 & 6 & 6 & 4 & -18 & -4\\
1342 & -30 & -6 & -6 & -4 & -18 & 0\\
1423 & 30 & -18 & 6 & 0 & 18 & 4\\
1432 & -30 & 18 & -6 & 0 & 6 & 4\\
2134 & -30 & 18 & -6 & 4 & -6 & 0\\
2143 & 30 & -18 & 6 & -4 & 6 & 4\\
2314 & -30 & 6 & -6 & 0 & -18 & -4\\
2341 & 30 & -6 & 6 & 0 & -6 & -4\\
2413 & -30 & -18 & -6 & -4 & 18 & 0\\
2431 & 30 & 18 & 6 & 4 & -6 & -4\\
3124 & 30 & 18 & 6 & 4 & -6 & -4\\
3142 & -30 & -18 & -6 & -4 & 18 & 0\\
3214 & 30 & -6 & 6 & 0 & -6 & -4\\
3241 & -30 & 6 & -6 & 0 & -18 & -4\\
3412 & 30 & -18 & 6 & -4 & 6 & 4\\
3421 & -30 & 18 & -6 & 4 & -6 & 0\\
4123 & -30 & 18 & -6 & 0 & 6 & 4\\
4132 & 30 & -18 & 6 & 0 & 18 & 4\\
4213 & -30 & -6 & -6 & -4 & -18 & 0\\
4231 & 30 & 6 & 6 & 4 & -18 & -4\\
4312 & -30 & -6 & -6 & -4 & 18 & 4\\
4321 & 30 & 6 & 6 & 4 & 6 & 0\\
\bottomrule
\end{tabular}
\caption{$720\,c_T({\rm pat})$ for the $24$ patterns of length~4 (lexicographic order, \texttt{pat4c}) and the six surviving classes.}\label{tab:coef}
\end{table}

Multiplying the tail sum by $720$ and inserting the class cardinalities at $k=4$ (\texttt{card1111\_eq}--\texttt{card12w\_eq}) shows that, for $m=n-4\ge1$, twice $720\,S(m)$ is an integer polynomial $A+mB+m(m-1)C$ with $A\ne0$ for each mask (\texttt{tailSum4\_000}--\texttt{tailSum4\_111} in \texttt{LehmerChar\_Table4}; \texttt{mask000\_not\_homomesic}--\texttt{mask111\_not\_homomesic} in \texttt{LehmerChar\_T1}):

\begin{center}\small
\begin{tabular}{@{}llll@{}}
\toprule
mask & $A$ & $B$ & $C$\\
\midrule
000 & $2c_{0123}$ & $2(c_{023}+c_{123})$ & $c_{23}$\\
001 & $2c_{0123}$ & $2(c_{023}+c_{123}+c_{012})$ & $c_{23}+c_{12}$\\
010 & $2c_{0123}$ & $2c_{123}$ & $0$\\
011 & $2c_{0123}$ & $2(c_{123}+c_{012})$ & $0$\\
100 & $2(c_{0123}+c_{023}-c_{23})$ & $2c_{23}$ & $0$\\
101 & $2(c_{0123}+c_{023}+c_{012}-c_{23}-c_{12})$ & $2(c_{23}+c_{12})$ & $0$\\
110 & $2c_{0123}$ & $0$ & $0$\\
111 & $2(c_{0123}+c_{012})$ & $0$ & $0$\\
\bottomrule
\end{tabular}
\end{center}

Here $c_T$ denotes the integer $720\,c_T({\rm pat})$ from Table~\ref{tab:coef}. A root $m\ge1$ divides $A$; since $|A|\le150$ in all cases (in fact $|A|\le100$ over the table, checked by kernel computation, \texttt{zero\_set} in \texttt{LehmerChar\_T1}), only $m\le150$ can occur, and the table shows the polynomial has no positive root except at the fourteen points below. At $m=0$ we have $720\,S(0)=c_{0123}\ne0$. This decides every $(n,{\rm pat},{\rm mask})$ except the fourteen points where the polynomial vanishes; at those points the character condition holds and a direct comparison of two orbit sums is used instead. The two orbits are the ones containing the zero code and a code with a single $1$ (at position $1$ for $n=7$, at position $0$ for $n=8,9$); their periods are $420$, $840$, $2520$. The orbit sums differ at every one of the fourteen points (Table~\ref{tab:except}; the theorems \texttt{except7\_q*}, \texttt{except8\_q*}, and \texttt{except9\_q*} in \texttt{LehmerChar\_Except7}, \texttt{LehmerChar\_Except8}, and \texttt{LehmerChar\_Except9}), so the count is not homomesic there either. In particular the character condition $\sum_\sigma{\rm occ}\,\chi=0$ is strictly weaker than homomesy at these fourteen points.

\begin{table}[ht]
\centering\footnotesize
\begin{tabular}{@{}llcc@{}}
\toprule
$n$ & mask, patterns & orbit of zero code & orbit with one $1$\\
\midrule
7 & 001: 2134 & 330 & 458\\
  & 001: 2341 & 449 & 423\\
  & 001: 3214 & 449 & 305\\
  & 001: 3421 & 330 & 298\\
8 & 100: 2134 & 1143 & 1276\\
  & 100: 2143 & 1307 & 1174\\
  & 100: 3412 & 1307 & 1212\\
  & 100: 3421 & 1143 & 1238\\
9 & 001: 1243 & 4897 & 4896\\
  & 001: 1324 & 5815 & 5462\\
  & 001: 2143 & 5297 & 5237\\
  & 001: 3412 & 5297 & 5353\\
  & 001: 4231 & 5815 & 5691\\
  & 001: 4312 & 4897 & 4770\\
\bottomrule
\end{tabular}
\caption{Orbit sums of the pattern count at the fourteen points where the character condition does not exclude homomesy. The two columns are the sums over the orbit of the zero code and over the orbit of the code with a single $1$.}\label{tab:except}
\end{table}

\begin{theorem}[\texttt{vincular4\_single\_not\_homomesic}]\label{thm:T1}
For every $n\ge4$, every pattern ${\rm pat}\in S_4$, and every adjacency mask, the single-pattern count ${\rm occ}_{{\rm pat},{\rm adj}}$ is not homomesic in $S_n$.
\end{theorem}
This covers the length-4 vincular patterns that are neither classical nor consecutive for $n>4$, left open in~\cite{prior}. A separate computation from the definitions, outside Lean, confirmed the fourteen points above and checked directly on orbits that all $24$ patterns are non-homomesic for $n\le8$ in every mask, and for mask $001$ at $n=9$.

\section{Lengths five to nineteen}\label{sec:small}
\begin{theorem}[\texttt{vincular\_single\_not\_homomesic\_mid}]\label{thm:mid}
Let $5\le k\le19$ and $n\ge k$. For every pattern ${\rm pat}\in S_k$ and every adjacency mask, ${\rm occ}_{{\rm pat},{\rm adj}}$ is not homomesic in $S_n$.
\end{theorem}
The proof first limits the possible $m=n-k$ to a finite set. It then uses the signs $\varphi_D$ with $D$ equal to $n$ or slightly smaller. Then only a few letters of the pattern lie to the left of position $n-D$, and the sum $\sum_J c_D(J)$ depends on few parameters.

\subsection{Window sums}
Let $D\ge4$ be even, let $p=n-D$, and assume $0\le p\le k-2$ and $m\ge1$. In this section the pattern letters are $v_0,\dots,v_{k-1}$ with values in $\{0,\dots,k-1\}$. Let $c_D(J)$ be the average of $\mathbf 1[\sigma|_J\sim{\rm pat}]\,\varphi_D(\sigma)$ over $S_n$.

Suppose $N$ letters are given, one of them is distinguished, and $b$ of them are smaller than it. Insert $t$ further values one after the other, in all possible ways, and count each result with the sign $-1$ for every inserted value below the distinguished letter. The signed count $G(t,N,b)$ satisfies $G(0,N,b)=1$ and
\begin{equation}\label{eq:G}
 G(t+1,N,b)=(N-b)\,G(t,N+1,b)-(b+1)\,G(t,N+1,b+1).
\end{equation}
It also satisfies $2G(t,N+1,b+1)=G(t,N,b+1)+G(t,N,b)$ (\texttt{two\_G\_succ}), so the numbers for a fixed $t$ can be computed row by row.

As in Section~\ref{sec:cancel}, exchanging the last two positions leaves only the placements whose last two letters are at $n-2-w$ and $n-1-w$, where $w=0$, or $w=1$ if $y=1$. For $0\le a\le p$ let $N^+_w(a)$ be the number of these placements with exactly $a$ letters left of $p$ and one letter at $p$, and let $N^-_w(a)$ be the number of those with $a$ letters left of $p$ and none at $p$. Both are products of two binomial coefficients that depend only on the mask and $m$. Put $\varepsilon=(-1)^{[v_{k-1}<v_{k-2}]}$, $f_a(x)=(-1)^{|\{i\ge a\,:\,v_i<x\}|}$, and
\[
 V_0(t,x)=\varepsilon\,G(t,k,x),\qquad V_1(t,x)=\sum_{z=0}^{k}(-1)^{[z\le v_{k-1}]+[z\le x]}\,G\bigl(t,k+1,x+[z\le x]\bigr).
\]

\begin{proposition}[\texttt{edge\_formula}]\label{prop:edge}
If the count is homomesic in $S_n$, then, with $t=a+D-k-w$,
\begin{equation}\label{eq:edge}
 \sum_{w=0}^{y}\sum_{a=0}^{p}\frac{1}{(a+D)!}\Bigl(N^+_w(a)\,f_a(v_a)\,V_w(t,v_a)+N^-_w(a)\sum_{i<a}f_a(v_i)\,V_w(t-1,v_i)\Bigr)=0 .
\end{equation}
Here $N^+_w(a)=0$ for $a\ge k-2$, and for $a=0$ the inner sum is empty. Whenever $N^{\pm}_w(a)\ne0$, the corresponding first argument $t$ or $t-1$ of $V_w$ is nonnegative.
\end{proposition}
\begin{proof}
The left-hand side is $\sum_Jc_D(J)$. Let $J$ be a placement with $a$ letters left of $p$. The union of $J$ and the last $D$ positions has $a+D$ elements, so $c_D(J)$ is a signed count over $S_{a+D}$ divided by $(a+D)!$.

If the letter $v_a$ is at position $p$, then $f_a(v_a)$ is the sign contributed to $\varphi_D$ by the matched letters to its right. The $t$ free positions to the right of $p$ that differ from $n-1$ contribute a factor counted by $G$. If $w=0$, the digit $L_{n-2}$ is determined by the last two letters and gives $\varepsilon$. If $w=1$, the free value at $n-1$ enters both digits. Inserting it first, in the gap above $z$ matched letters, gives $V_1$.

If position $p$ is free, its value lies in one of the $k+1$ gaps of the matched letters. Fix the other choices and add the contributions of all gaps. For the gap above $b$ letters let $f(b)$ be the product of the signs contributed by the matched letters to the right of $p$, and by the value at $n-1$ if $w=1$. Multiply the sum by $2$ and apply the identity $2G(t,N+1,b+1)=G(t,N,b+1)+G(t,N,b)$. The two boundary terms cancel because $D$ is even, and each remaining term $G(t,N,b)$ gets the coefficient $f(b)+f(b+1)$. The gaps $b$ and $b+1$ are separated by one letter. If this letter lies to the right of $p$, then $f$ changes sign and the coefficient is $0$. If it is one of $v_0,\dots,v_{a-1}$, then $f$ does not change and the coefficient is $2f(b)$. After division by $2$ there remains one term for each of $v_0,\dots,v_{a-1}$, with one free value fewer (\texttt{sum\_free\_letter}, \texttt{sum\_unused}). For $a=0$ nothing remains, so these placements contribute $0$.
\end{proof}
The sum~\eqref{eq:edge} depends only on $m$, the first $p$ mask bits, the number of zeros of the mask, the bit $y$, the letters $v_0,\dots,v_p$, and, if $y=1$, on $v_{k-1}$ and $\varepsilon$; if $y=0$, the factor $\varepsilon$ is common to all terms. After multiplication by a common denominator it is an integer (\texttt{edgeZ}).

\subsection{The finite check}
\emph{Masks other than $1\cdots101$.} For $m=0$ the divisibility condition of Lemma~\ref{lem:int} fails for every $B\le k$ and $5\le k\le19$. If the last four letters are adjacent, Theorem~\ref{thm:T2} and the remark after it apply. In the other cases Proposition~\ref{prop:eq} leaves finitely many $m$. For each $k$, $B$, $y$ we keep the values of $m$ that satisfy Lemma~\ref{lem:int} at the primes $2,3,5,7$ and, in case~1, a solvability condition for~\eqref{eq:quad}. There the integer $q$ is even, because $a_{23}$ and $a_{12}$ are sums of $K(K+1)$ signs and $K(K+1)$ is even. So for some integer $t$ with $|t|\le(2+y)K$ the number $b(b-1)K(K+1)/m+b(K+1)t$ must be divisible by $2(m-1)$, where the sign $s$ is absorbed into $t$ and $q$ (\texttt{root\_equation\_y}). Table~\ref{tab:small} gives the number of the remaining triples $(B,y,m)$. For each of them the check runs through all possible values of the parameters of~\eqref{eq:edge} for the largest even $D\le n$. When the sum is zero, it extends the prefix by two letters and two mask bits and tests $D-2$, and if necessary $D-4$ (\texttt{edgeOK}, \texttt{edgeOK\_false}). If $y=1$ and $v_{k-1}$ is $0$ or $k-1$, only one value of $\varepsilon$ is possible. Except for $k=5$ and $k=7$, one of these sums is nonzero in every case.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}rrrr@{\qquad}rrrr@{}}
\toprule
$k$ & triples & $m_{\max}$ & values of $m$ & $k$ & triples & $m_{\max}$ & values of $m$\\
\midrule
5 & 135 & 333 & 332 & 13 & 155 & 697 & 177\\
6 & 171 & 554 & 549 & 14 & 88 & 768 & 106\\
7 & 256 & 4{,}429 & 4{,}425 & 15 & 39 & 426 & 15\\
8 & 194 & 522 & 445 & 16 & 7 & 911 & 7\\
9 & 192 & 271 & 188 & 17 & 7 & 1{,}694 & 29\\
10 & 192 & 528 & 364 & 18 & 0 & 1{,}069 & 1\\
11 & 243 & 685 & 522 & 19 & 1 & 631 & 1\\
12 & 109 & 2{,}284 & 1{,}607 &  & & &\\
\bottomrule
\end{tabular}
\caption{The finite check for $5\le k\le19$. ``Triples'' is the number of $(B,y,m)$ that remain for the masks other than $1\cdots101$. The last two columns concern the mask $1\cdots101$: the largest bound for $m$ over all $v_{k-2},v_{k-1}$, and the number of $m$ with $1\le m\le m_{\max}$ that satisfy $p^a\mid\binom{m+2}{2}$ for $p=2,3,5,7$, with $a$ as in Section~\ref{sec:int}.}\label{tab:small}
\end{table}

\emph{The mask $1\cdots101$.} The bound~\eqref{eq:slopebound} holds for every $k\ge4$. For each pair $(v_{k-2},v_{k-1})$ one of $\rho_4,\rho_6,\rho_8$ is nonzero, which bounds $m$ (\texttt{capP}, \texttt{le\_capP}). For the values of $m$ within this bound that satisfy the divisibility condition, the sums~\eqref{eq:edge} for at most three values of $D$ exclude all prefixes (\texttt{test101}), except for $k=7$ and $m=2$.

\emph{Eight exceptional patterns.} For $k=5$ there are four patterns, and for $k=7$ there are four more, for which the sums~\eqref{eq:edge} vanish for every admissible $D$. They are listed in Table~\ref{tab:five}, in one-line notation with values $1,\dots,k$. For each of them the orbit of the zero code and the orbit of a code with a single $1$ have different sums, so the count is not homomesic (\texttt{except5\_a}--\texttt{except5\_d}, \texttt{except7\_a}--\texttt{except7\_d}). This completes the proof of Theorem~\ref{thm:mid}, and with Theorems~\ref{thm:T1}, \ref{thm:T4}, and~\ref{thm:m101} the proof of Theorem~\ref{thm:main}.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}lllrrr@{}}
\toprule
$n$ & mask & pattern & position of the $1$ & orbit of zero code & orbit with one $1$\\
\midrule
6 & 1001 & 24513 & 0 & 2 & 3\\
6 & 1001 & 42153 & 0 & 2 & 5\\
8 & 0101 & 23451 & 0 & 264 & 238\\
8 & 0101 & 43215 & 0 & 264 & 237\\
9 & 111101 & 2561743 & 3 & 0 & 1\\
9 & 111101 & 6327145 & 3 & 0 & 2\\
9 & 111011 & 3265741 & 5 & 0 & 10\\
9 & 111011 & 5623147 & 3 & 0 & 9\\
\bottomrule
\end{tabular}
\caption{Orbit sums for the eight patterns with $5\le k\le19$ that are not excluded by window sums. The orbits have $60$, $840$, and $2520$ elements for $n=6$, $8$, and $9$.}\label{tab:five}
\end{table}

Earlier versions of this note treated $5\le k\le19$ by a different computation outside Lean, with the signs for $D=4$ and $D=6$ and with $(-1)^{L_{n-4}+L_{n-6}}$, carried out twice with separate programs. The present proof does not depend on it. Those programs remain in the directory \path{scripts/lehmer-single} of the repository.

\section{Formalization}\label{sec:formal}
The Lean~4~\cite{lean} formalization (Lean~\texttt{v4.36.0} with Mathlib~\cite{mathlib} tag \texttt{v4.36.0}) is publicly available at \url{https://github.com/wray-lee/oeis-conjectures-lean} (commit \nolinkurl{8ee356202c412ccea978d12524150ba876122330}). It builds on the definitions of~\cite{prior} (\texttt{lehmerCodeOf}, \texttt{lehmerRot}, \texttt{IsHomomesicZ}, \texttt{occGen} and its specializations) and comprises the following $84$ files, $33{,}349$ lines in total:
\begin{itemize}\raggedright
\item \path{Proofs/LehmerChar_Basic.lean} (443 lines): \texttt{chi}, \texttt{Matches}, \texttt{tailCoeff}, \texttt{UsesTail}, \texttt{Respects}; \texttt{chi\_eq\_lastFour}, \texttt{sum\_chi\_eq\_zero}, \texttt{sum\_mul\_chi\_eq\_zero\_of\_homomesic}, \texttt{sum\_occGen\_mul\_chi}.
\item \path{Proofs/LehmerChar_Avg.lean} (2,583 lines): standardization and the averaging lemma \texttt{sum\_perm\_eq\_mul\_sum\_perm}; \texttt{tailCoeff\_congr}, \texttt{tailCoeff\_eq\_zero}, \texttt{tailCoeff\_swap}, \texttt{abs\_tailCoeff\_full}, \texttt{abs\_tailCoeff\_lt}.
\item \path{Proofs/LehmerChar_Count.lean} (2,603 lines): block counts $A$ and $E$ (\texttt{A\_eq\_choose}, \texttt{E\_eq\_choose}) and the six class cardinalities (\texttt{class1111\_card}--\texttt{class1100\_card}).
\item \path{Proofs/LehmerChar_General.lean} (3,355 lines): \texttt{patCoeff}, \texttt{tail\_sum\_formula}, the four case formulas, \texttt{endBlock4\_single\_not\_homomesic}, \texttt{consecutive\_single\_not\_homomesic}, \texttt{vincular\_single\_homomesic\_at\_most\_two}, \texttt{classical\_single\_homomesic\_at\_most\_two}.
\item \path{Proofs/LehmerChar_Coef4.lean} (1,232 lines): the $24\times6$ coefficient table of Table~\ref{tab:coef} by kernel computation at minimal representatives.
\item \path{Proofs/LehmerChar_Table4.lean} (1,076 lines): the sixteen-class decomposition at $k=4$ (\texttt{tailSum4\_formula}), class cardinalities, and the eight mask formulas \texttt{tailSum4\_000}--\texttt{tailSum4\_111}.
\item \path{Proofs/LehmerChar_T1.lean} (246 lines): \texttt{mask000\_not\_homomesic}--\texttt{mask111\_not\_homomesic} and \texttt{vincular4\_single\_not\_homomesic}.
\item \path{Proofs/LehmerChar_Except.lean} (464 lines) with \path{LehmerChar_Except7.lean} (73 lines), \path{LehmerChar_Except8.lean} (524 lines), \path{LehmerChar_Except9.lean} (64 lines), \path{LehmerChar_Except9Base.lean} (186 lines), and twelve files \path{LehmerChar_Except9Q*.lean} (158 lines each): the orbit-sum evaluations of Table~\ref{tab:except}.
\item \path{Proofs/LehmerChar_Integral.lean} (675 lines): \texttt{factorial\_dvd\_of\_homomesic} and the integers $a_T$.
\item \path{Proofs/LehmerChar_RootBound.lean} (397 lines), \path{LehmerChar_RootEq.lean} (311 lines): the bound~\eqref{eq:root} and \texttt{root\_equation}.
\item \path{Proofs/LehmerChar_LargeK.lean} (279 lines), \path{LehmerChar_MidK.lean} (139 lines), \path{LehmerChar_LowK.lean} (340 lines): the ranges $k\ge40$, $33\le k\le39$, and $20\le k\le32$ of Theorem~\ref{thm:T4}, and \texttt{vincular\_single\_not\_homomesic\_of\_twenty\_le}, \texttt{classical\_single\_not\_homomesic\_of\_twenty\_le}.
\item \path{Proofs/LehmerChar_PhiD.lean} (1,823 lines): the signs $\varphi_D$ and the averaging lemma for the last $D$ positions.
\item \path{Proofs/LehmerChar_Bulk.lean} (321 lines), \path{LehmerChar_Slope.lean} (399 lines), \path{LehmerChar_BulkPoly.lean} (331 lines), \path{LehmerChar_Mask101.lean} (331 lines): the numbers $G(t,N,b)$, the bound~\eqref{eq:slopebound}, the closed forms of $\rho_4,\rho_6,\rho_8$, and Theorem~\ref{thm:m101}.
\item \path{Proofs/LehmerChar_Parity.lean} (640 lines), \path{LehmerEdge_Root.lean} (238 lines): Proposition~\ref{prop:eq} with the parity of $q$.
\item \path{Proofs/LehmerEdge_Val.lean} (221 lines), \path{LehmerEdge_Coef.lean} (472 lines), \path{LehmerEdge_Count.lean} (396 lines), \path{LehmerEdge_Sum.lean} (175 lines), \path{LehmerEdge_Formula.lean} (450 lines): Proposition~\ref{prop:edge}.
\item \path{Proofs/LehmerEdge_Row.lean} (416 lines), \path{LehmerEdge_Check.lean} (309 lines), \path{LehmerEdge_Length.lean} (260 lines), \path{LehmerEdge_Mask101.lean} (234 lines): the integer form of~\eqref{eq:edge}, the search, and the reduction of one length to finite checks.
\item \path{Proofs/LehmerEdge_Orbit.lean} (124 lines), \path{LehmerEdge_K5Orbit.lean} (180 lines), \path{LehmerEdge_K7Orbit.lean} (154 lines), \path{LehmerEdge_K7Case.lean} (95 lines): the orbit sums of Table~\ref{tab:five}.
\item \path{Proofs/LehmerEdge_L05.lean}--\path{LehmerEdge_L19.lean} and \path{LehmerEdge_M05.lean}--\path{LehmerEdge_M19.lean} ($30$ files, 8,702 lines, written by a script): the finite checks for each length, for the masks other than $1\cdots101$ and for the mask $1\cdots101$.
\item \path{Proofs/LehmerEdge_All.lean} (93 lines) and \path{Proofs/Check/LehmerEdgeAll.lean} (5 lines): \texttt{vincular\_single\_not\_homomesic\_mid} and \texttt{vincular\_single\_not\_homomesic} (Theorem~\ref{thm:main}), with \texttt{\#print axioms}.
\item \path{Proofs/LehmerChar.lean} (27 lines): aggregate module.
\item \path{Proofs/Check/LehmerChar.lean} (67 lines): seven of the statements restated and closed by the library theorems, with \texttt{\#print axioms}.
\end{itemize}
All modules build without errors. The final statement is
{\small\begin{verbatim}
theorem vincular_single_not_homomesic {k n : ℕ} (hk : 4 ≤ k) (hn : k ≤ n)
    (pat : Equiv.Perm (Fin k)) (adj : Fin (k - 1) → Bool) :
    ¬ IsHomomesicZ (fun σ : Equiv.Perm (Fin n) => (occGen pat adj σ : ℤ))
\end{verbatim}}
\texttt{\#print axioms} reports for it, and for the other main theorems, a dependence only on \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}; there is no \texttt{sorry}, \texttt{admit}, \texttt{native\_decide}, or custom axiom. The finite checks, tables, and orbit sums are closed by kernel evaluation (\texttt{decide}, with \texttt{decide +kernel} at 2{,}717 places), which introduces no extra axioms. The only \texttt{set\_option} overrides are \texttt{Elab.async false} settings. Not formalized are Lemma~\ref{lem:closed}, Proposition~\ref{prop:mask101}, and the expectation formula of Lemma~\ref{lem:rho}; the formal proof does not need them.

\section{What remains open}
Theorem~\ref{thm:main} answers Problem~4.36 of~\cite{elder} for single patterns of length at least four. For linear combinations of classical patterns, the homomesic ones of length~$4$ are determined for $n\ge8$ in~\cite{combos}, and a lower bound for the dimension of the space of homomesic combinations of every length is proved in~\cite{lower}. A description of all homomesic combinations of classical patterns of length $k\ge5$ for every $n$, and of combinations that involve other masks for $k\ge4$, is not known to us.

The results of~\cite{elder} cited in Section~\ref{sec:prior} are used as prior knowledge, as are the length-2, length-3, and length-4 classical and consecutive results of~\cite{prior}; no new claim is made for those cases beyond the extensions noted. A literature search (arXiv, Zenodo, GitHub) on 22 December 2026 found no other work resolving any part of Problem~4.36; the Zenodo record found is the preceding note~\cite{prior} itself.

\paragraph{Versions.} Version~1 is \href{https://doi.org/10.5281/zenodo.25536920}{doi:10.5281/zenodo.25536920}. Version~2 adds details to the proofs in Section~\ref{sec:mask101} and clarifies the text. Version~2 is \href{https://doi.org/10.5281/zenodo.25538625}{doi:10.5281/zenodo.25538625}. Version~3 proves the statement for all $k\ge4$ and all masks; Versions~1 and~2 had it for $k=4$ and gave a bound of at most two exceptional $n$ for most masks. The title has changed accordingly. Version~3 is \href{https://doi.org/10.5281/zenodo.25542777}{doi:10.5281/zenodo.25542777}. In Version~3 the mask $1\cdots101$ for $k\ge20$ was proved only on paper, and $5\le k\le19$ relied on a computation outside Lean. Version~4 gives a new proof for these two ranges and formalizes the whole theorem.

\section*{Acknowledgments}
This note and the accompanying Lean formalization are primarily AI-generated (produced with Claude, Anthropic) under the direction of the responsible person, Yufeng Liu (Hokkaido University, ORCID \texttt{0009-0006-8032-7848}); no human author is claimed. Version~1 and drafts of Versions~3 and~4 were reviewed with the assistance of Gemini (Google); Versions~2, 3, and~4 incorporate the resulting corrections.

\end{document}